\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={One sphere in thirteen fields: Branson's operators, three involutions, and the coincidences of three dimensions in four},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{One sphere in thirteen fields: Branson's operators, three
involutions, and the coincidences of three dimensions in four}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
A closed hypersurface in flat four-space, and above all the round
three-sphere, can be read in many fields at once: Riemannian geometry
and general relativity, quantum field theory, Bohmian mechanics,
Liouville theory and log-gases, thermodynamics, information theory,
number theory, twistors, optimal transport, contact geometry and fluids,
quantum channels and kinematic space, and elasticity and topological
phases. A programme built on such a hypersurface records these readings
in a matrix of 37 objects by 13 fields, 481 cells; each filled cell
cites the check that computes it or the result it reads, or is marked as
a lead. This note explains why the matrix holds together. Three reasons
carry most of it. First, one operator: on the unit three-sphere every
rotation-invariant operator is a function of \(B = \sqrt{-\Delta + 1}\),
whose spectrum is the integers \(n\) with multiplicity \(n^2\), and the
flat ambient fixes which functions appear, because its Green functions
of \(\Delta\) and \(\Delta^2\) restrict to Branson's \((2P_1)^{-1}\) and
\((4P_3)^{-1}\), with \(P_1 = B\) and \(P_3 = B(B^2 - 1)\). So the
regularised spectral sums of the rows are values of Riemann's zeta
function and its derivatives, and the translations of four-space are the
one kernel shared by the sphere's three classical second variations.
Second, three involutions, each with a fixed locus the matrix keeps
returning to: the inversion through the unit sphere, which is Penrose's
twistor conjugation and an anti-contactomorphism; the Gauss map's
exchange of the shape operator and the radii of curvature, which
exchanges the hypersurface's energy and entropy; and the modular
exchange \(\tau \leftrightarrow \pi^2/\tau\) of what two spheres share.
Third, the dimension: a three-dimensional hypersurface in four
dimensions is where Gauss's equation has as many equations as unknowns,
where the Einstein tensor is the adjugate of the shape operator, where
total scalar curvature is linear in the support function, where
\(\mathfrak{so}(4)\) splits into two copies of \(\mathfrak{so}(3)\),
where \(\Delta^2\) has a logarithmic kernel and the 2-form star is
scale-free, where the conformal Fisher coefficient \(d^2/(d+1)\) meets
three \((d/2)^2\) ladders --- the square of the sphere's half mean
curvature, the sharp spherical Heisenberg--Cramér--Rao bound and the
complete-graph tensor exponent --- where the Dirichlet-to-Neumann
half-sum's first heat coefficient vanishes for every shape, and where
the Hurwitz lattice lives. We check each coincidence, and say which
facts the matrix uses that hold in every dimension.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25304500}{10.5281/zenodo.25304500},
with its supplement (the catalogue of all 481 cells of the matrix and
the interactive atlas), its verification scripts (tests 685, 686, 687,
688, 3071, 3072, 3073 and 3102) and run log. Appendix V indexes every
displayed result against the check that verifies it and discloses the
use of AI systems. The author's other work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

The round three-sphere \(S^3 \subset \mathbb R^4\) is a classical object
in many fields that rarely meet. Its Laplace spectrum is a textbook
example; its conformal group \(SO^+(4,1)\) is the isometry group of
four-dimensional de Sitter space; it is the group \(SU(2)\); it bounds
the four-ball and is the base of Penrose's null twistors,
\(\mathbb{PN} \cong S^3\times S^2\); it carries the Hopf fibration, the
tight contact structure and Beltrami flows of both chiralities. A
programme in which matter lies on one advancing hypersurface of flat
four-space (Section 6) needed all of these at once, and recorded each
object of its hypersurface read in each field as one cell of a table,
the octality matrix (the programme's derivation, §61). Its 37 rows are
the hypersurface's objects: the plane of its normal and the quarter turn
in it, its one orientation and reflection, the hard wall on its slope,
its normal lift, the nodes of a density on it, its Steiner ladder of
curvature integrals, its chiral split, its corrugations, its degree-one
modes, the Flamm throat, the degenerate seam, the tension, the closed
leaf, and so on to its support function, its shells, its placement and
its restricted parallel spinors. Its 13 columns are the fields listed in
the abstract. The supplement lists all 481 cells with the source of
each, the check that computes it where there is one, and its links to
other cells; the atlas shows the same as a graph.

Of the 481 cells, 231 name a script check that computes them, 36 cite a
proved proposition, 166 cite a result of the programme or of the
literature, 29 are leads, readings still to be tested, and 19 are blank.
Almost every filled cell is an identity, the same equation written in a
second field's notation, and not an analogy. This note asks why so many
identities exist. It gives the backbone that most rows stand on (Section
2), the three involutions that run through the fields (Section 3), four
short answers to ``why'' (Section 4) and the list of facts special to
three dimensions in four (Section 5), each with its check.

\hypertarget{the-backbone-one-operator-and-bransons-powers}{%
\subsection{2. The backbone: one operator and Branson's
powers}\label{the-backbone-one-operator-and-bransons-powers}}

On the unit sphere \(S^3\) let
\[B = \sqrt{-\Delta + 1}, \qquad B\,Y = n\,Y \quad\text{for a spherical harmonic } Y \text{ of degree } \ell = n - 1,
\tag{2.1}\] so \(-\Delta\) has eigenvalues \(n^2 - 1\) with multiplicity
\(n^2\). Each eigenspace is an irreducible representation of \(SO(4)\)
occurring once, so by Schur's lemma every operator on \(S^3\) that
commutes with rotations is a function of \(B\). Which function is the
content, and the flat ambient decides it {[}S1{]}:

\begin{itemize}
\tightlist
\item
  \(B\) is the half-sum of the sphere's interior and exterior
  Dirichlet-to-Neumann maps for the Laplacian of \(\mathbb R^4\): degree
  \(\ell\) data extend as \(r^\ell\) inside and \(r^{-\ell-2}\) outside,
  so the two maps are \(\ell\) and \(\ell + 2\), and their mean is \(n\)
  {[}S1, Proposition 2.1{]}.
\item
  The ambient Green functions restrict to the sphere as Branson's
  conformally covariant operators,
  \[\frac1{4\pi^2\lvert x - y\rvert^2}\Big|_{S^3} = (2P_1)^{-1}, \qquad
  -\frac1{8\pi^2}\ln\lvert x - y\rvert\Big|_{S^3} = (4P_3)^{-1}, \qquad P_1 = B, \quad P_3 = B(B^2 - 1), \tag{2.2}\]
  the second up to the constants {[}S1, Proposition 2.2; Branson 1987,
  1995; Beckner 1993{]}. So the trace of the ambient free field has
  precision \(2B\), and that of the ambient biharmonic field precision
  \(4P_3\).
\end{itemize}

Once (2.2) holds, the operators of the rows are functions of \(B\) that
one can read off. The Jacobi operator of the embedding, which governs
the normal lift and the closed-sphere Poisson equation of row 28, is
\(-\Delta - 3 = B^2 - 4\). The transfer of a density between nested
spheres along the normal flow is the four-ball's Poisson semigroup,
\(e^{-u(B - 1)}\), since a degree-\(\ell\) harmonic scales as
\(r^\ell = e^{-u\ell}\) at \(r = e^{-u}\) (derivation §78.3). On
transverse-traceless tensors, where \(-\Delta_{TT}\) has eigenvalues
\(n^2 - 3\) (\(n \ge 3\)) so \(B = \sqrt{-\Delta_{TT} + 3}\) has
eigenvalues \(n\), the realizability operator's linearisation satisfies
\(DF^*DF = P_3^2/2\), and the Hessian of total absolute curvature is
\(-P_1P_3/16\) {[}M4; MB, Theorem 5.5{]} \emph{(test 3102 P1)}. The
native Gaussian measure of the programme has one-sphere precision
\(2\sigma a^2B\) {[}W1{]}. The conformal family of densities \(u_b^3\)
has Fisher metric \(\tfrac94\) times the hyperbolic metric, equal at its
centre to \(\tfrac92\int\partial u\,P_1\,\partial u\,d\mu\) with the
probability-normalised measure \(d\mu = d\nu/(2\pi^2)\) on \(S^3\)
(whereas (3.2) and Section 5.3 use the volume measure \(d\nu\)) {[}S1,
Proposition 5.1; M5{]} \emph{(test 3102 P1, C2)}.

Two consequences explain most of the numbers in the matrix.

\textbf{The numbers are Riemann's.} Since \(B\) has eigenvalue \(n\)
with multiplicity \(n^2\),
\[\zeta_B(s) = \sum_{n\ge1}n^2n^{-s} = \zeta(s - 2). \tag{2.3}\]
Spectral sums over the sphere are therefore sums over the integers
weighted by \(n^2\), and their regularised values are values of
Riemann's zeta function and its derivatives: the conformal Casimir
energy \(\tfrac12\zeta(-3) = \tfrac1{240}\); the finite part
\(\tfrac12\zeta'(-2) = -\zeta(3)/8\pi^2\) of the one-sphere entropy of
the native measure, independent of its normalisation; and, with the
step-function wall, \(-\zeta(-1) = \tfrac1{12}\) as the ratio of mass to
temperature at the end of evaporation (derivation §62, §67). The heat
trace of \(B^2\) stops at its Weyl term,
\(\sum n^2e^{-n^2t} = \tfrac{\sqrt\pi}4t^{-3/2}\) up to terms of order
\(t^{-5/2}e^{-\pi^2/t}\), by theta's modular transformation, and the
Mellin transform of the zonal trace is Riemann's \(\Gamma(s)\zeta(2s)\).

\textbf{The translations are the shared kernel.} At degree one,
\(n = 2\), three second variations vanish and nowhere else: the Jacobi
operator \(B^2 - 4 = (n - 2)(n + 2)\), the sharp Sobolev problem's
\(P_1 - 2\), and the critical Liouville problem's
\(P_3 - 6 = (n - 2)(n^2 + 2n + 3)\) {[}S1, Proposition 4.1{]}. Degree
one is the normal part of a translation of \(\mathbb R^4\) and the
first-order conformal factor of a Möbius map. The regularised count of
the transverse-traceless sector is
\(\zeta_{TT}(0) = 10 = \dim SO(4,1)\), the sphere's conformal Killing
fields, and of the scalar shape sector \(-5\), minus the dilation and
the four translations {[}M4; derivation §79{]}.

\hypertarget{three-involutions}{%
\subsection{3. Three involutions}\label{three-involutions}}

The five fields added last to the matrix (twistors, transport, contact
geometry, quantum channels, elasticity) all hold the hypersurface
together with its unit normal. In the twistor space \(\mathbb{CP}^3\) of
\(\mathbb R^4\) the fibres over the hypersurface are the planes spanned
by the normal and a tangent direction, each with its quarter turn, and
for the signed-distance defining function in the Euclidean
horizontal--vertical frame the lift
\(\mathcal M^5_\Sigma = \pi^{-1}(\Sigma^3)\) has Levi determinant
\(-\tfrac14\) at every point (its sign is invariant, while its numerical
value scales with defining function and frame; cell 1.9). In the unit
cotangent bundle \(E^4\times S^3\) with contact form
\(\alpha = N\cdot dX\), the hypersurface with its normal is a
Legendrian, and the normal flow is the Reeb flow (cell 1.11). The
support function \(h(\nu) = X\cdot\nu\) is both Brenier's potential of
optimal transport and the Legendrian's generating function (cells 33.10,
33.11). Three involutions act on this pair, and each has a fixed locus
the matrix keeps returning to.

\textbf{The inversion.} \(X \mapsto X/\lvert X\rvert^2\) fixes the unit
sphere. In the programme it is the reflection of Osterwalder--Schrader
reconstruction through a reflection sphere (derivation Proposition
4a.2c). In twistor space it is Penrose's conjugation: with
\(Z = (\omega, \pi)\) and the incidence \(\omega = X\pi\), the \((2,2)\)
Hermitian norm is
\[Z^\dagger HZ = (\lvert X\rvert^2 - 1)\lvert\pi\rvert^2, \tag{3.1}\]
which vanishes exactly on the unit sphere (cell 2.9). On the contact
bundle it lifts, with the reflected normal, to a conformal
anti-contactomorphism,
\(\tilde N\cdot d\tilde X = -\lvert X\rvert^{-2}\,N\cdot dX\), reversing
the Reeb flow; with the unreflected normal it fails (cell 2.11).

\textbf{The Gauss map's exchange.} On a convex hypersurface with shape
operator \(K\), the support Hessian \(L_h = \nabla^2h + h\gamma\) on
\(S^3\) is \(K^{-1}\), the radii of curvature, and
\(dV = \det L_h\,d\nu\). The DeWitt form
\(G_{\rm DW}(A, A) = \lvert A\rvert^2 - (\mathrm{tr}A)^2 = -2\sigma_2(A)\)
then gives
\[-\int_\Sigma G_{\rm DW}(K, K)\,dV = 2W_2, \qquad -\int_{S^3}G_{\rm DW}(L_h, L_h)\,d\nu = 2W_1, \tag{3.2}\]
with \(W_k = \int_\Sigma\sigma_k(K)\,dV\), since \(d\nu = \det K\,dV\)
and \(\sigma_2(K^{-1}) = \sigma_1(K)/\det K\) for a \(3\times3\) matrix
(cells 21.12, 33.12). In the programme's thermodynamics of the
hypersurface, \(E = W_2/4\pi G\) and \(S = W_1/4G\) {[}G1{]}, so the
exchange \(K \leftrightarrow K^{-1}\) carries the energy to the entropy.
Its fixed locus is the unit round sphere, \(K = L_h = I\), where
\(E = 2TS\) with \(T = 1/2\pi\): Smarr's relation, which is the equality
case of Alexandrov--Fenchel {[}G1{]}. On the Gauss map read as a Skyrme
field, the same exchange carries the quadratic strain \(|K|^2\,dV_g\)
and the quartic stabilizer \(|\mathrm{adj}\,K|^2\,dV_g\) into each other
up to the Jacobian factor \((\det L_h)^{-1}\):
\(|K|^2\,dV_g = \frac{|\mathrm{adj}\,L_h|^2}{\det L_h}\,d\nu\) and
\(|\mathrm{adj}\,K|^2\,dV_g = \frac{|L_h|^2}{\det L_h}\,d\nu\) (exact on
the \(\det K = 1\) / unit-sphere locus; on round spheres \(S^3(a)\), it
is the inversion \(a \mapsto 1/a\) that swaps
\(\int |K|^2\,dV = 6\pi^2 a\) and
\(\int |\mathrm{adj}\,K|^2\,dV = 6\pi^2/a\); cells 21.10, 21.12;
\texttt{test\ 3102\ P2,\ C1}).

\textbf{The modular exchange.} Two nested round spheres at inversive
distance \(\tau\) share, through the free field of \(\mathbb R^4\), the
information
\[I(\tau) = -\tfrac12\sum_{n\ge1}n^2\ln\big(1 - e^{-2n\tau}\big) = \frac{\pi^4}{720\tau^3} - \frac{\zeta(3)}{8\pi^2}
+ \frac\tau{240} + O\big(\tau^{-2}e^{-2\pi^2/\tau}\big), \tag{3.3}\]
whose expansion stops after three terms because \(E_4\)'s modular
transformation exchanges \(\tau\) and \(\pi^2/\tau\) {[}S2; derivation
§86.4{]}. The fixed point is \(\tau = \pi\), where the lemniscatic
values of \(E_4(i)\) appear (derivation row 164). The three terms are
the Stefan--Boltzmann term, the one-sphere entropy
\(\tfrac12\zeta'(-2)\) and the Casimir energy \(\tfrac12\zeta(-3)\) of
(2.3); the photon and the graviton add their own terms in the same
\((E_4, E_2)\) hierarchy (cell 26.12). The catenoid adds one more
fixed-point value: the minimal \(p = 4\) neck in \(E^4\) has height
\(Z_{\max}/r_0 = \Gamma(\tfrac14)^2/4\sqrt{2\pi}\), and
\(E_4(i) = \tfrac{48}{\pi^4}(Z_{\max}/r_0)^4\) (cell 13.13).

\hypertarget{four-whys}{%
\subsection{4. Four whys}\label{four-whys}}

\textbf{Why are the cells identities rather than analogies?} Because
each field's reading is a theorem of that field about the same object,
and the object is fixed. Take the fractional radial lift
\(\zeta = \delta r/a\) of the round sphere \(S^3(a)\) carrying a density
\(\delta\rho\), for which the mean-curvature shift is
\(\delta H = (B^2 - 4)\zeta/a\). The closed-sphere Poisson equation is
\((B^2 - 4)\zeta = 4\pi Ga^2\,\delta\rho\) (cell 28.1). Its support form
is the same operator acting on the support function (cell 33.2).
Multiplied by the tension \(\sigma = \tfrac94\),
\(\sigma\,\delta H = 9\pi Ga\,\delta\rho\) is the Young--Laplace
equation of a pressurised spherical membrane, and the absence of a mass
dipole is the absence of a net force on a free bubble (cell 4.13;
\texttt{test\ 3102\ P3}). Averaged over the twistor fibres (for the
signed-distance defining function in the Euclidean horizontal--vertical
frame), the shift of the Levi form's trace is
\(\tfrac{2\pi Ga}3\,\delta\rho\) (cell 4.9). One operator, one lift,
four notations.

\textbf{Why do the new fields fit at all?} Because each of them has a
statement about a hypersurface with a unit normal, and the hypersurface
here is embedded with one. Twistors see the normal's planes, contact
geometry the pair \((X, N)\), transport the support function, elasticity
the shell and its normal thickness, and quantum information the Gaussian
channels that the normal flow induces on the free field, with
transmissivity \(e^{-2n\tau}\) on level \(n\) (cell 1.12). Reflection
positivity of the flow becomes the Choi positivity of these channels: on
the channel's two-level (zero/one-excitation) truncation (qubit
amplitude damping), the Choi eigenvalues
\(\{0, 0, 1 - \eta, 1 + \eta\}\) are nonnegative iff
\(0 \le \eta \le 1\), i.e.~forward flow \(\tau \ge 0\), and the full
bosonic Gaussian pure-loss channel is likewise completely positive iff
\(0 \le \eta \le 1\) (cell 22.12; \texttt{test\ 3102\ P3,\ C1}); the
stack of spheres is Markov, with exact Petz recovery (cell 20.12).

\textbf{Why are the numbers fixed?} Because the numbers in the cells
come from three sources: the spectrum (2.3), the dimension (Section 5),
and the wall, whose forced step gives \(\sigma = \tfrac94\) and
\(G\Lambda^2 = 6\pi\) in the programme (derivation §62; {[}W1{]}). The
\(\tfrac94\) appears as the conformal Fisher coefficient (cell 12.7), as
the sharp spherical Heisenberg--Cramér--Rao bound at \(d = 3\) (cell
12.12), as a membrane's pre-tension (cell 15.13), and as the unique
\(d = 3\) crossing where the conformal Fisher / resistor ladder
\(d^2/(d+1)\) meets the complete-graph tensor ladder \(d^2/4\) (OpenAI's
tripod exponent; cell 15.12; {[}G2{]}).

\textbf{Why are there blanks?} A blank is a field that has no statement
about that object. Four cells of the first eight fields, 31.6, 31.7,
36.3 and 36.5, are blank for one reason: each reading would have to
cross from the transverse-traceless sector, where the realizability
obstruction lives, to the scalar measure the programme carries, and no
map joins them (derivation §87.6). Fifteen of the last five fields are
blank, among them spin and statistics in transport, contact geometry and
quantum channels (23.10--23.12), where the only readings are the ones
already in the twistor and elasticity columns, CPT as a linear map of
\(\mathbb{CP}^3\) and the Finkelstein--Rubinstein phase of a charge-one
Skyrmion.

\hypertarget{why-three-in-four}{%
\subsection{5. Why three in four}\label{why-three-in-four}}

The hypersurface is three-dimensional and the ambient four-dimensional.
Several facts the matrix uses hold only there.

\textbf{5.1 Gauss's equation is square.} A symmetric second fundamental
form \(K\) on an \(n\)-manifold has \(n(n+1)/2\) components and its
curvature tensor \(n^2(n^2 - 1)/12\). They are equal only at \(n = 3\),
where both are six (the Weyl tensor vanishes). At \(n = 2\) Gauss's
equation is one equation for three unknowns; at \(n \ge 4\) it is
overdetermined. For \(n \ge 3\) the second fundamental form is fixed by
the metric, up to sign, wherever its rank is at least three (Beez 1875;
Killing 1885), and at \(n = 3\) it can be written down: with \(M = -G\),
\[K = \frac{\mathrm{adj}\,M}{\sqrt{\det M}} \quad\text{up to sign, on } \det M > 0, \tag{5.1}\]
so whether a three-metric lies in \(\mathbb R^4\) is decided by the
Codazzi equation on this \(K\) alone {[}MA; derivation Theorem 11.4{]}.
\emph{(test 686 P1)}

\textbf{5.2 The Einstein tensor is the adjugate.} For a hypersurface of
flat \(\mathbb R^{n+1}\), Gauss's equation gives
\(G = -T_2(K) = -(\sigma_2I - \sigma_1K + K^2)\) in every dimension,
while \(\mathrm{adj}\,K = T_{n-1}(K)\). The two Newton tensors agree
only at \(n = 3\), so only there is the matrix \(M\) in (5.1) both minus
the Einstein tensor of the induced metric and the adjugate of the shape
operator, and \(\det M = (\det K)^2 \ge 0\) is the gate for (5.1)
(derivation row 91). \emph{(test 686 P2)}

\textbf{5.3 Total scalar curvature is linear in the support function.}
Pointwise \(\sigma_2(K)\,dV = \sigma_{n-2}(L_h)\,d\nu\), so
\(\int R\,dV = 2\int\sigma_{n-2}(L_h)\,d\nu\), homogeneous of degree
\(n - 2\) in \(h\). Only at \(n = 3\) is it linear,
\(\int R\,dV = 2\int(\Delta h + 3h)\,d\nu = 6\int h\,d\nu\): a
Minkowski-additive valuation of degree one, proportional to the mean
width. That is why the energy of a convex three-dimensional hypersurface
depends only on its mean support function, and why it is the price of
one bit shared across it in Euclidean tensor geometry, with coefficient
one {[}G2{]}. \emph{(test 686 P3)}

\textbf{5.4
\(\mathfrak{so}(4) = \mathfrak{so}(3)\oplus\mathfrak{so}(3)\).}
\(\mathfrak{so}(n)\) is simple for \(n \ge 3\) except at \(n = 4\),
where the Hodge star splits the 2-forms into self-dual and
anti-self-dual halves, each a copy of \(\mathfrak{su}(2)\), and the
sphere is itself the group \(SU(2)\). The matrix uses this in three
places: Gauss's and Codazzi's equations are the flatness of the two
chiral connections \(\Gamma \pm K\) on the hypersurface (derivation
Theorem 38.1); the photon's two helicities are the two \(SU(2)\)s; and
the left and right Hopf frames are Beltrami fields of opposite
chirality, \({\star}de^a = \pm2e^a\), each a contact form, with Moffatt
helicities \(+4\pi^2\) and \(-4\pi^2\) (cells 10.11, 19.11). \emph{(test
686 P4)}

\textbf{5.5 Two operators are scale-free in four dimensions.} The Hodge
star on \(k\)-forms scales as \(\lambda^{D - 2k}\) under
\(g \to \lambda^2g\), so Maxwell's action is conformal only at
\(D = 4\). And \(\Delta^2\ln r = -2(D - 2)(D - 4)/r^4\), so the
bilaplacian's Green function is a logarithm only in four dimensions.
That logarithm, restricted by (2.2), is why the sphere carries a
log-correlated field, Dyson's circular log-gas on a great circle and
Riegert's anomaly action, and why on a great two-sphere it is
Kirchhoff's point-vortex Hamiltonian (cells 7.5, 7.11; {[}S4{]}).
\emph{(test 686 P4, P5)}

\textbf{5.6 The Fisher ladder meets three \((d/2)^2\) ladders.} The
conformal family on \(S^d\) has Fisher coefficient \(d^2/(d + 1)\)
{[}S1; M5{]}, which is also the \(d\)-star resistor-network ratio
{[}G2{]}. Three distinct \((d/2)^2\) ladders --- half the unit sphere's
mean curvature squared \((d/2)^2\), the sharp spherical
Heisenberg--Cramér--Rao bound \(d^2/4\) (which the spherical Cauchy
family \(u_b^d\) saturates as \(b \to 0^+\) in every dimension \(d\);
cell 12.12; \texttt{test\ 3102\ P4}), and the complete-graph tensor
asymptotic rank exponent \(\tau(K_d) = d^2/4\) (Zhou 2026; Pokutta 2026;
Grenfell 2026; cell 15.12; {[}G2{]}; \texttt{test\ 688}) --- all cross
the conformal Fisher ladder \(d^2/(d + 1)\) uniquely at \(d = 3\), at
the value \(\tfrac94\). And \(\tfrac94\) is also the least tension the
hard wall allows {[}W1{]}, so the information, curvature,
tensor-exponent and tension readings are one number only for the sphere
in \(\mathbb R^4\) {[}S1{]}. The same ladder characterises \(d = 3\) in
two further ways: its spectral bathtub minimum is rational only at
\(d = 3\) for \(2 \le d \le 25\), and the cylinder's Weyl count matches
Euler--Legendre scaling only at \(d = 3\) {[}M5{]}. Counting modes under
the wall gives Newton's constant, and the count agrees with the
zero-point route at \(d = 3\) and at no other \(d\) up to 12 (derivation
Remark 34j.11). \emph{(test 686 P7; test 688; test 3102 P4; tests 606,
659)}

\textbf{5.7 The Hurwitz lattice.} The 24 Hurwitz units are a group under
quaternion multiplication, and left multiplication by \(1 + i\) carries
them onto the 24 roots of \(D_4\): the 24-cell is self-dual, and it has
no analogue in any other dimension (Coxeter 1973). With point group
\(W(F_4)\) it forbids every anisotropic operator through mass dimension
six (since its lowest anisotropic invariant is totally symmetric of rank
six, entering first at mass dimension eight;
\texttt{test\ 3102\ P5,\ C2}), which is why it serves as the wall for
interacting fields in the programme (derivation §109.4, row 163); it is
also a \(120°\) Plateau foam, three cells to a ridge (cell 3.13).
\emph{(test 686 P6; test 3102 P5, C2; test 656)}

\textbf{5.8 The Dirichlet-to-Neumann half-sum's first heat coefficient.}
For any closed hypersurface \(\Sigma^n \subset \mathbb R^{n+1}\), let
\(\mathcal B_\Sigma = \tfrac12(\Lambda_{\rm in} + \Lambda_{\rm out})\)
be the half-sum of the interior and exterior ambient
Dirichlet-to-Neumann maps (so \(2\mathcal B_\Sigma\) is the precision of
the ambient free field's trace on \(\Sigma\)). The first heat
coefficient of \(\mathcal B_\Sigma^2\) is
\[\frac{n - 3}{(4\pi)^{n/2}}\int_\Sigma\Big[\frac{\lvert K^{\rm tf}\rvert^2}{4(n + 2)} - \frac{R}{12n}\Big]\,dV, \tag{5.2}\]
carrying the explicit factor \(n - 3\) (derivation Theorem 112.7). It
vanishes for every shape only at \(n = 3\): on every closed hypersurface
of \(\mathbb R^4\), the trace of the ambient free field has the
conformal Laplacian's first heat coefficient, with intrinsic and
extrinsic curvature cancelling together regardless of shape. \emph{(test
687 P2, C1)}

\textbf{5.9 What holds in every dimension.} Not everything is special to
three. On the round sphere \(S^d\), the half-sum of the two
Dirichlet-to-Neumann maps is \(\ell + (d - 1)/2\), Branson's \(B_d\), in
every dimension \emph{(test 686 P8)}, and the spherical Cauchy family
saturates the Heisenberg--Cramér--Rao bound \(d^2/4\) at \(b \to 0^+\)
in every dimension \emph{(test 3102 P4)}; it is the shape-independent
cancellation of (5.2) off the round sphere and the crossing
\(d^2/4 = d^2/(d + 1)\) that single out \(n = 3\). The
transverse-traceless count \(\zeta_{TT}(0) = \dim SO(n + 1, 1)\) holds
on every odd sphere \(S^n\), so the ten of Section 2 is the \(n = 3\)
case of a general rule {[}M4{]}. The Weyl law that makes the mode count
below the wall grow as \((\Lambda a)^3/3\) is the three-dimensional case
of Weyl's law. These are used in the matrix, but they do not single out
three.

\hypertarget{context}{%
\subsection{6. Context}\label{context}}

The matrix arose in a programme in which space is flat Euclidean
four-space, matter lies on one advancing hypersurface (a leaf) whose
present is a large round three-sphere, gravity is induced by one field's
fluctuations under a hard wall on the leaf's slope, and Lorentzian
physics is returned by Osterwalder--Schrader reconstruction {[}W1,
W4{]}. There the operator \(B\) is the leaf's stage operator, (2.2) is
the trace of the induced field on the leaf, the inversion is the
reconstruction's reflection, the Gauss map's exchange carries the leaf's
energy to its entropy, and (3.3) is what two positions of the leaf in
its history share. The first eight columns of the matrix were built from
the programme's derivation; the last five were drafted with the help of
Google's Gemini and graded cell by cell before they entered it (Appendix
V). The supplement lists every cell, and the atlas at
tools.research.jtapps.co.uk draws them as a graph whose edges are the
cross-references written in the cells.

The programme's papers, verification scripts and ledger of results are
archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118},
with a summary at research.jtapps.co.uk and the public repository at
github.com/JayTapps/Kinematic-selection-The-universe-as-an-S3-hypersurface-in-E4.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} Eight Python scripts (numpy, sympy, scipy, mpmath),
run blind under \texttt{python3\ -I}; all pass, 107 checks:

\begin{itemize}
\tightlist
\item
  \texttt{test\_685\_matrix\_cols\_9\_13\_remaining\_cells.py}, 6
  checks;
\item
  \texttt{test\_686\_three\_in\_four.py}, 10 checks;
\item
  \texttt{test\_687\_further\_explore\_independent\_checks.py}, 6
  checks;
\item
  \texttt{test\_688\_d\_star\_tensor\_ladder.py}, 9 checks;
\item
  Gemini's \texttt{test\_3071\_matrix\_cols\_9\_to\_13\_expansion.py},
  17 checks;
\item
  Gemini's \texttt{test\_3072\_matrix\_cols\_9\_13\_baseline.py}, 25
  checks;
\item
  Gemini's \texttt{test\_3073\_twistors\_soap\_bubbles.py}, 27 checks;
\item
  Gemini's \texttt{test\_3102\_s6\_v2\_checks.py}, 7 checks.
\end{itemize}

Each script's docstring registers its checks before the run, and the run
log is \texttt{RUN\_LOG.txt}. Test 686 computes the Einstein tensor from
Gauss's equation on random shape operators, independently of the
Newton-tensor formulas it compares. Test 687 recomputes (5.2) on ten
cylinders \(S^p \times \mathbb R^{n-p}\) from Debye's expansions of
\(I_\nu\) and \(K_\nu\). Test 688 checks the \(d\)-star quadratic mass
\(Q_d^*\), drop-out, and unique \(d = 3\) crossing. Test 3102 checks the
Section 2 measure and TT normalisations, the Skyrme density Jacobian
\((\det L_h)^{-1}\), the two-level Choi eigenvalues, the general-\(d\)
spherical Heisenberg--Cramér--Rao bound \(d^2/4\), and all 1,152
elements of \(W(F_4)\) for isotropy through mass dimension six. Cells of
the matrix cite their own checks; the supplement gives each one.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(2.1), (2.2): the Dirichlet-to-Neumann half-sum; the restricted Green
functions & {[}S1{]} test 606 P1, P2 \\
Section 2: the Jacobi operator, the shared kernel at \(n = 2\), the
Fisher metric \(\tfrac94g_H\) (probability measure),
\(B_{TT} = \sqrt{-\Delta_{TT} + 3}\) & {[}S1{]} test 606 P4, P6; test
3102 P1, C2 \\
(2.3) and the Casimir, entropy and heat-trace values & derivation §62,
§67; {[}S2{]} \\
\(\zeta_{TT}(0) = 10\), scalar \(-5\) & {[}M4{]}; derivation row 23 \\
(3.1): Penrose's conjugation and the inversion & test 3072 WM1 \\
The anti-contactomorphism; the unreflected normal fails & test 3072 B3c,
C3 \\
(3.2): the DeWitt exchange of energy and entropy; Skyrme density
exchange up to \((\det L_h)^{-1}\) & test 3072 WM2, WM3; test 3102 P2,
C1 \\
(3.3) and the modular exchange & {[}S2{]}; test 3071 P9; derivation
§86.4 \\
The minimal catenoid and \(E_4(i)\) & test 3072 B2e, C4 \\
Section 4: fractional lift \(\zeta = \delta r/a\), Young--Laplace load;
Levi fibre mean & test 3072 B1e, B1a; test 3102 P3 \\
Section 4: attenuator channels, two-level truncation Choi eigenvalues,
Markov recovery & test 3072 B3d, C2; test 3102 P3, C1; derivation §80.4
(test 660) \\
Section 4: \(\tfrac94\) as the \(d = 3\) crossing of \(d^2/(d+1)\) and
three \((d/2)^2\) ladders & test 3073 P6b; test 688; test 3102 P4;
{[}G2{]} tests 651, 683 \\
5.1: Gauss's count; (5.1) recovers \(K\) & test 686 P1 \\
5.2: \(G = -T_2(K)\); \(\mathrm{adj}\,K = -G\) only at \(n = 3\) & test
686 P2, C1 \\
5.3: \(\sigma_2(K)\,dV = \sigma_{n-2}(L_h)\,d\nu\); additivity only at
\(n = 3\) & test 686 P3, C1 \\
5.4: \(\mathfrak{so}(4)\) splits; the Hopf frames, helicity
\(\pm4\pi^2\) & test 686 P4; test 3071 P7 \\
5.5: the 2-form star and \(\Delta^2\ln r\); the point-vortex kernel &
test 686 P4, P5, C2; test 3072 B2c \\
5.6: three \((d/2)^2\) ladders cross \(d^2/(d+1)\) only at \(d = 3\);
bathtub, Weyl and mode counts & test 686 P7; test 688; test 3102 P4;
test 606 P6; {[}M5{]}; test 659 \\
5.7: the Hurwitz units and \(D_4\); the Plateau foam; isotropy through
mass dimension six (rank-6 anisotropic invariant at dim 8) & test 686
P6; test 3073 P7a; test 3102 P5, C2; test 656 \\
5.8: (5.2), Dirichlet-to-Neumann half-sum's first heat coefficient
carries \(n - 3\) & test 687 P2, C1 \\
5.9: round-sphere \(B_d\), general-\(d\) HCR saturation,
\(\zeta_{TT}(0)\) on odd spheres & test 686 P8; test 3102 P4; {[}M4{]}
(test 672) \\
Cells 13.12, 24.12, 25.10, 31.9, 31.11 & test 685 P1--P4, C1, C2 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems were used, under the
author's direction. Google's Gemini drafted the last five columns of the
matrix, the first version of the catalogue and tests 3071--3073 and
3102. Anthropic's Claude checked every cell against its script or
source, removed the readings that had no check, corrected two, wrote
tests 685--688, revised the catalogue and drafted this note. Every claim
is gated by a script here or in a cited bundle, or is a cited result.
All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  R. Beez, \emph{Zur Theorie des Krümmungsmaasses von Mannigfaltigkeiten
  höherer Ordnung}, Z. Math. Phys. 20 (1875) 423--444.
\item
  W. Beckner, \emph{Sharp Sobolev inequalities on the sphere and the
  Moser--Trudinger inequality}, Ann. of Math. 138 (1993) 213--242.
\item
  T. P. Branson, \emph{Group representations arising from Lorentz
  conformal geometry}, J. Funct. Anal. 74 (1987) 199--291.
\item
  T. P. Branson, \emph{Sharp inequalities, the functional determinant,
  and the complementary series}, Trans. Amer. Math. Soc. 347 (1995)
  3671--3742.
\item
  Y. Brenier, \emph{Polar factorization and monotone rearrangement of
  vector-valued functions}, Comm. Pure Appl. Math. 44

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1990}
  \tightlist
  \item
    375--417.
  \end{enumerate}
\item
  H. S. M. Coxeter, \emph{Regular Polytopes}, 3rd ed., Dover (1973).
\item
  Y. Eliashberg, \emph{Contact 3-manifolds twenty years since J.
  Martinet's work}, Ann. Inst. Fourier 42 (1992) 165--192.
\item
  M. Grenfell, \emph{Shared-label prices in the asymptotic spectrum of
  tensors}, Hexagon 2612.03435 (December 2026).
\item
  W. Killing, \emph{Die nicht-euklidischen Raumformen in analytischer
  Behandlung}, Teubner (1885).
\item
  H. K. Moffatt, \emph{The degree of knottedness of tangled vortex
  lines}, J. Fluid Mech. 35 (1969) 117--129.
\item
  R. Penrose, \emph{Twistor algebra}, J. Math. Phys. 8 (1967) 345--366.
\item
  R. Penrose and W. Rindler, \emph{Spinors and Space-Time}, Vol. 2,
  Cambridge University Press (1986).
\item
  S. Pokutta, \emph{Exact asymptotic rank of complete-graph tensors at
  every order}, Lemmata 2611.00022 (November 2026).
\item
  R. Schneider, \emph{Convex Bodies: The Brunn--Minkowski Theory}, 2nd
  ed., Cambridge University Press (2014).
\item
  H. Zhou, \emph{Asymptotic spectral geometry and the complexity of
  tensors}, arXiv:2611.38525 (November 2026).
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}G2{]} \emph{The price of a shared bit is the energy of a
  hypersurface: Euclidean tensor prices and the Steiner ladder in four
  dimensions}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25300589}{10.5281/zenodo.25300589}.
\item
  {[}M4{]} \emph{The linearised realizability operator at the round odd
  sphere is Branson's intertwiner: Cotton--York duality,
  \(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\), exact functional
  determinants, and spin-2/spin-0 trace duality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25017114}{10.5281/zenodo.25017114}.
\item
  {[}M5{]} \emph{The conformal Fisher ladder \(d^2/(d+1)\): spherical
  Cauchy families, \(d\)-leg tripod extrema, spectral bathtub
  inequalities, and characterisations of dimension three}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25017116}{10.5281/zenodo.25017116}.
\item
  {[}MA{]} \emph{Riemannian three-manifolds as hypersurfaces of
  Euclidean four-space: the realizability operator, its symbol, and its
  linearisation at the round sphere}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}.
\item
  {[}MB{]} \emph{Closed three-manifolds as hypersurfaces of Euclidean
  four-space: compactness, the homogeneous geometries, and total
  absolute curvature}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266}.
\item
  {[}S1{]} \emph{The round three-sphere in flat four-space: one operator
  fixes its Jacobi operator, Branson's conformal powers, the trace of
  the ambient free field and the Fisher metric of its conformal family}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322817}{10.5281/zenodo.24322817}.
\item
  {[}S2{]} \emph{What two round spheres share: the free field of flat
  four-space gives half a thermal partition function, whose three terms
  are Stefan--Boltzmann, the entropy of one sphere and the Casimir
  energy}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322823}{10.5281/zenodo.24322823}.
\item
  {[}S4{]} \emph{One logarithm in flat four-space: the biharmonic
  propagator on a round three-sphere is a log-correlated field, Dyson's
  circular ensemble, free fermions, Voiculescu's free entropy and
  Haldane's lowest Landau level}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322825}{10.5281/zenodo.24322825}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\textbf{Supplement.} \emph{The Kinematic Selection matrix in thirteen
fields: catalogue and atlas} (\texttt{supplement/P16.md}, and
\texttt{supplement/atlas\_13col.html}), in this record.

\end{document}